\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage[letterpaper,left=.99in,right=.99in,top=.86in,bottom=.89in]{geometry}
\usepackage{xcolor,graphicx,caption,placeins}
\definecolor{inkblue}{HTML}{164A55}
\usepackage[colorlinks=true,linkcolor=inkblue,urlcolor=inkblue,citecolor=inkblue]{hyperref}
\hypersetup{pdftitle={Detecting irreversibility in bounded-flip Markov chains},pdfauthor={Mark Gladden - Astra 6.2}}
\pdfinfoomitdate=1 \pdftrailerid{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf1}
\newcommand{\ep}{\varepsilon}
\newcommand{\calA}{\mathcal A}
\newcommand{\calD}{\mathcal D}
\newcommand{\KL}{D_{\rm KL}}
\newcommand{\kl}{\operatorname{kl}}
\newcommand{\sym}{\mathbin{\triangle}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\pos}[1]{(#1)_+}

\numberwithin{equation}{section}
\title{Detecting irreversibility in bounded-flip Markov chains}
\author{Mark Gladden - Astra 6.2\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle\vspace{-1.5ex}
\begin{abstract}
Suppose one jump of a continuous-time Markov chain flips at most \(q\) time-even bits, but its rate may depend on every bit. With a uniform stationary law and a prescribed energy tilt, \(2q\) elementary bit insertions and baseline field derivatives in total suffice to distinguish any violation of detailed balance from every finite-state stationary reversible hidden chain with the same readout and tilt rules. Signed tests indexed by flip sets attain the bound. It is sharp in the worst case. A reversible and an irreversible chain agree on every lower-order kernel at arbitrary times. Structured nonuniform laws admit a weighted upper bound. On one three-bit family, two passive snapshots of \((a,b)\) at a fixed lag give a mean of magnitude comparable to \(\sqrt{\sigma}\), where \(\sigma\) is the baseline entropy production rate. At fixed testing errors, the resulting inverse-\(\sigma\) exposure exponent is optimal even with full paths, bounded feedback and free independent uniform resets. Observing and controlling only \(a\), or only \((a,c)\), instead requires at least order \(\sigma^{-2}\) freshly prepared blocks of bounded duration. A one-bit controlled score attains this block exponent at sufficiently small fixed cadence near equilibrium. These statistical rates concern the specified family and channels, not all bounded-flip chains.
\end{abstract}

\section{Two different costs of detecting a current}
Record two spins \(a,b\) at the start and end of a short movie. Under stationary reversible dynamics the two numbers \(\E[a(0)b(t)]\) and \(\E[b(0)a(t)]\) agree. If they differ, no reversible mechanism can explain the observations, even one with unobserved states and a non-Markovian record. Equality is quite another matter. On the three-bit example in Section~\ref{sec:power}, this difference detects weak driving to first order. If only \((a,c)\) are observed and controlled, relabeling the unobserved \(b\) makes the whole record invariant under a change of drive sign. Even feedback cannot distinguish those signs. For bounded blocks this symmetry also changes the cost of testing against zero drive.

We ask first for a certificate that works without knowing where the current flows. All that is known of a jump is its maximum number of flipped coordinates. Rates need not be local functions. A useful distinction here is between the number of bits a jump \emph{changes} and the number of bits one must inspect to predict its \emph{rate}. Only the former is bounded. Our first result counts elementary factors, or \emph{legs}, in response and correlation functions. It does not count trials, field settings or time resolution.

\begin{theorem}[Sharp ideal order]\label{th:order}
Suppose the actual chain on \(N\) bits has the uniform stationary law and each jump flips at most \(q\) bits. Use the calibrated tilt and equilibrium comparison class of Section~\ref{sec:contract}. A finite family of signed linear functionals of at most \(2q\) legs vanishes on every equilibrium comparison. At least one member is strictly positive on any actual chain that violates detailed balance. For each \(q\ge1\) there exist an irreversible and a reversible chain on \(2q\) bits whose mixed data of every order below \(2q\) agree. This agreement includes repeated baseline derivatives at arbitrary times, but does not assert agreement at nonzero field amplitude.
\end{theorem}

The distinction between \emph{which order} and \emph{how much data} matters even with three spins. Section~\ref{sec:power} gives rates for which the largest of the universal signed contact means is order \(\sigma^2\). Yet two snapshots of \(a,b\) suffice with \(O(\sigma_0^{-1})\) independent preparations for the promise \(\sigma\ge\sigma_0\). Section~\ref{sec:info} shows why this does not contradict a lower bound of order \(\sigma^{-2}\) blocks for observation and control of \(a,c\). In one case \(b\) is measured. In the other its unobserved sign can absorb a reversal of the drive.

The proof of Theorem~\ref{th:order} has two parts. Filtering jumps that flip \emph{at least} the indices in a chosen set produces cheap response operators. One needs inclusion--exclusion only on a diagonal factor. The resulting undetermined terms are currents on strictly larger flip sets and disappear for a maximal nonzero current (Section~\ref{sec:upper}). Conversely, a signed sum over paired coordinates confines a circulating perturbation to Walsh characters of degree \(q\). A perturbative experiment must reach this subspace from both ends (Section~\ref{sec:lower}). Sections~\ref{sec:windows} and \ref{sec:conditioning} treat finite windows and the size of the contact means.

\paragraph{Related work.}
Lippiello, Corberi, Sarracino and Zannetti give all-order response expansions and contact terms for spin dynamics \cite[\S\S III--V]{lippiello}. Cho and Sun formulate invariance and reversibility constraints on polynomial moments for prescribed stochastic Ising dynamics \cite[\S2.3, Lemmas 2--3]{cho}. For a known transition matrix, the cycle condition characterizes reversibility on each closed irreducible class \cite[Theorem 1]{pistone}. Strang uses Walsh--Hadamard modes on the cube and studies weak rotation and dissipation \cite[\S\S3.4.2 and 7.3.2]{strang}. Here the data are response kernels of the labels, not measured microscopic rates. Lynn, Holmes, Bialek and Schwab decompose the temporal asymmetry of local transitions into a hierarchy of interaction orders \cite{lynn}. Here the unknown rates may have arbitrary context, and order counts individual response and readout insertions over a history, not the number of variables in a transition marginal. Cheng, Bao and Hou derive increasingly tight entropy bounds from multitime correlations \cite{cheng}. In a special lumping case, one microscopic edge per observed channel pair suffices to remove ambiguity between channels; with distinguishable observation profiles, dense sampling can recover the full dissipation. Our bound limits the number of bits a jump changes, not the number of edges grouped by a readout. We count legs rather than sampling times and test reversible competitors of arbitrary finite hidden dimension under the protocol below. In the statistical example we use the classical cross-correlation asymmetry studied by Vu, Vo and Saito \cite[Eqs.~(5)--(7)]{vu}. Their finite-time dissipation bounds control how large the asymmetry can be. We need a lower bound on its magnitude at a common cadence for a specific family, followed by a comparison with the full law on a different observation channel. The jump likelihood used for that comparison is standard \cite[\S2.2, Eq.~(2.5)]{maes}.

Franco, Kepka and Vel\'azquez study a different reciprocity experiment: inject one species in a linear reaction network and measure another. For their probe pair, stable pathwise detailed balance implies detailed balance when the graph has no cut vertex \cite[Theorem~5.5]{franco}. Their converse assumes stability under rate perturbations; it does not count field derivatives and bit readouts. For energy perturbations, Baiesi, Maes and Wynants identify the excess escape-rate term in linear response \cite[Eqs.~(4), (6)--(7)]{baiesi}. With single-bit flips and uniform stationarity, the singleton contact test is a short-lag specialization of their fluctuation--dissipation relation with the same spin as perturbation and readout. Work-weighted endpoint reweighting at equilibrium is also classical; see Hummer and Szabo \cite[Eq.~(4) and the attribution there to Crooks]{hummer}.

The alternating signs on transversals in Section~\ref{sec:lower} are those of a classical minimum-volume combinatorial trade \cite[Lemma~4]{ghorbani}. The rotating square used there for \(q=1\) is a special case of Dobrynin and Stroujkova's four-state sensor \cite[Fig.~1 and Eqs.~(1)--(5)]{dobrynin}: in their notation the four rates are \((1+\alpha,1-\alpha,1-\alpha,1+\alpha)\). Their persistence covariance is negative on this square for nonzero bias, ruling out a finite-state equilibrium realization of its binary record. This is a two-bit result, distinct from the tuned three-bit contact cancellation in Section~\ref{sec:power}. For ordinary autocovariances, the positive spectral measure of a reversible chain gives classical moment constraints \cite[Prop.~1(1)]{berg}.

\section{Observation and control}\label{sec:contract}
Write \(s^D\) for \(s\in\{-1,1\}^N\) with the coordinates in the nonempty set \(D\) flipped. With destination rows and source columns, the actual generator satisfies
\[
 W_{s^D,s}=w_D(s),\quad W_{s,s}=-\sum_D w_D(s),\quad
 w_D\ge0,\quad w_D=0\text{ if }|D|>q.
\]
There is one aggregate rate per pair of states. All entropies here describe these transitions, not unobserved reservoir channels. A declared family \(\calD\subseteq\{D:1\le |D|\le q\}\) contains every possible nonzero direction, and \(\calA\) consists of the nonempty subsets of its members. When only \(q\) is known one can use all directions of size at most \(q\). Rates may vanish, even on an entire direction. Uniform stationarity \(Wu=0,\ u=2^{-N}\one\), is assumed only where stated. Positivity of all rates or irreducibility is not needed for Theorem~\ref{th:order}.

An equilibrium competitor is a finite chain on a set \(H\) with stationary law \(\pi\), detailed balance \(W_{xy}\pi_y=W_{yx}\pi_x\), and deterministic time-even labels \(s(x)\in\{-1,1\}^N\). Its states may carry repeated labels. Neither the bound \(q\) nor uniform stationarity is imposed on it. Work on the support of \(\pi\). On the actual and comparison models alike, a field \(h\in\R^N\) changes the rates by
\begin{equation}
 W^h_{xy}=W_{xy}e^{h\cdot(s(x)-s(y))/2}\quad(x\ne y),\qquad
 W^h_{yy}=-\sum_{x\ne y}W^h_{xy}.\label{eq:tilt}
\end{equation}
Every trial starts from the stationary law of its own \emph{unperturbed} generator. Readouts are exact and fields calibrated throughout. Jumps between identical observed labels are allowed. The compensating escape rate in \eqref{eq:tilt} is part of the control assumption.

An insertion of a single bit in a stationary multitime correlation and a derivative in one elementary field direction at \(h=0\) each cost one leg, counting repetitions. Arbitrary observation times, prescribed bounded piecewise-continuous field profiles on each finite interval for the derivatives, coincident-time limits and derivatives in interval lengths are allowed in the ideal experiment. Deterministic sums or integrals of these kernels incur no extra legs per summand. For example, with \(M_f=\diag(f)\) an ordered product of \(M_f\)'s and propagators has expectation \(\one^\top M_{f_k}e^{t_{k-1} W}\cdots M_{f_1}\pi\). Differentiating one gap at zero inserts \(W\). Differentiating a short constant-field propagator first in duration at zero and then in fields inserts \(B_I=\partial_I W^h|_{h=0}\). Separate ordered short intervals realize products of these factors. The character \(\chi_I=\prod_{i\in I}s_i\) costs \(|I|\) insertions. Thus an ideal bound on legs says nothing about estimating a derivative from noisy data, about how many directions must be tried, or about how fine the time mesh must be.

\section{Filtering jumps by inclusion}\label{sec:upper}
Set \(p_D=(-1)^{|D|}\), \(f_D(x,y)=\prod_{i\in D}\tfrac{1-s_i(x)s_i(y)}{2}\), and write \(\odot\) for entrywise multiplication. In the actual model \(F_I=f_I\odot W\) keeps precisely the jumps on sets containing \(I\). In a hidden model it uses only a symmetric mask on the two lists of labels. In either case put
\[
 K_I=F_I M_{\chi_I},\qquad
 \lambda_I(y)=\sum_x (F_I)_{xy}.
\]

\begin{lemma}[Parity and the escape rate]\label{le:cheap}
Both \(K_I\) and the diagonal operator \(V_I=M_{\chi_I\lambda_I}\) are available at cost \(|I|\). For \(D\in\calD\) define
\begin{equation}
 G_D=\sum_{I\in\calA:\,I\supseteq D}(-1)^{|I|-|D|}V_I M_{\chi_{I\setminus D}}.
 \label{eq:G}
\end{equation}
It is real diagonal in either model and equals \(M_{\chi_Dw_D}\) in the actual model.
\end{lemma}
\begin{proof}
Multiplying the mask by the source parity places precisely one bit insertion per index:
\[
 K_I=2^{-|I|}\sum_{A\subseteq I}(-1)^{|A|}
 M_{\chi_A} W M_{\chi_{I\setminus A}}.
\]
A transition surviving the mask contributes the factor \(p_I\chi_I(y)\) to \(B_I\), while every other off-diagonal entry is zero. Compensating on the diagonal gives \(B_I=p_I(F_I-M_{\lambda_I})M_{\chi_I}\). Therefore \(K_I-p_I B_I=V_I\). On the cube, \(\lambda_I=\sum_{E\supseteq I}w_E\). The coefficient of \(w_E\chi_D\) in \eqref{eq:G} is \(\sum_{D\subseteq I\subseteq E}(-1)^{|I|-|D|}\), equal to \(\one_{\{E=D\}}\). The inversion need not produce true event rates in a hidden chain whose jumps change more labels.
\end{proof}

\begin{prop}[Triangular identity]\label{pr:tri}
For a model with stationary law \(\pi\) define
\begin{equation}
 S_D=\one^\top(K_DG_D-p_DG_DK_D)\pi.\label{eq:SD}
\end{equation}
This is a linear functional of at most \(2q\) legs and vanishes for every reversible comparison. On the actual uniformly stationary chain,
\begin{equation}
 S_D=Q_D+\sum_{E\supsetneq D}\E_u[w_Dj_E],
 \qquad j_E(s)=w_E(s)-w_E(s^E),\quad Q_D=\tfrac12\E_u[j_D^2].
 \label{eq:triangle}
\end{equation}
\end{prop}
\begin{proof}
An \(I\)-summand in \(G_D\) costs \(2|I|-|D|\) legs. Multiplication by \(K_D\) brings the cost to \(2|I|\le2q\). Products here are within one stationary expectation, not products of means. Under a hidden null use stationary similarity \(A\mapsto\widehat A=\Pi^{-1/2}A\Pi^{1/2}\), \(\Pi=\diag\pi\). Since \(\widehat W\) is symmetric, so is \(\widehat F_D\). The parity satisfies \(M_{\chi_D}F_D=p_DF_DM_{\chi_D}\). Thus \(\widehat K_D^\top=p_D\widehat K_D\), and \(\widehat G_D^\top=\widehat G_D\). The stationary scalar in \eqref{eq:SD} is the quadratic form of a skew-symmetric matrix at \(\sqrt\pi\), hence is zero.

In the actual model a jump on \(E\supseteq D\) changes \(\chi_D\) by \(p_D\). Multiplying in the two orders gives
\[
 S_D=\sum_{s,E\supseteq D}\pi(s)w_E(s)[w_D(s)-w_D(s^E)]
 =\sum_{s,E\supseteq D}w_D(s)
 [\pi(s)w_E(s)-\pi(s^E)w_E(s^E)].
\]
The last formula holds for any actual stationary law. With \(\pi=u\), pairing \(s\) and \(s^D\) in the \(E=D\) term gives \eqref{eq:triangle}.
\end{proof}

If detailed balance fails, some \(j_D\) is not identically zero. Choose an inclusion-maximal such \(D\). In \eqref{eq:triangle} every strict-superset term vanishes identically, so \(S_D=Q_D>0\). This proves the upper assertion of Theorem~\ref{th:order}. The other tests need not be nonnegative, and pooling their signed means may cancel evidence. Taking the maximum after the individual means are known is nonlinear post-processing, not a single nonnegative linear certificate. At \(q=2\) each pair test gives \(S_{ij}=Q_{ij}\). Only after the pair currents vanish can one replace each singleton test by \(Q_i\). Figure~\ref{fig:contain} shows which cross terms can remain.
\begin{figure}[htb]
\centering
\includegraphics[width=.97\linewidth]{figures/containment.pdf}
\caption{\textbf{A test sees its own direction and its supersets.} Inclusion pattern for three bits with all singleton and pair flips declared, under uniform stationarity. Rows index tests \(S_D\); columns index current directions \(E\). A marked cell is an allowed term, not evidence that its value is nonzero. Empty cells cannot contribute. Any pair row isolates its own square, while a singleton row may contain signed pair contributions.}
\label{fig:contain}
\end{figure}

\begin{cor}[Structured nonuniform laws]\label{cor:weighted}
Let \(\pi>0\) be stationary in the actual model. Suppose every
\(g_D(s)=\sqrt{\pi(s)/\pi(s^D)}\) has a Walsh expansion supported on sets \(T\) satisfying \(|T\setminus D|\le d\). A family of at most \(3q+d\)-leg tests separates every irreversible chain in this class from the same hidden nulls. For a product stationary law one may take \(d=0\).
\end{cor}
\begin{proof}
Insert \(M_{\chi_T}\) alongside \(G_D\) and call the resulting statistic \(S_D[\chi_T]\), replacing \(G_D\) in both products by \(G_DM_{\chi_T}\). Both factors in this replacement are real diagonal so the null proof is unchanged. The endpoint factor in an \(I\)-summand is now \(\chi_{(I\setminus D)\sym T}\), hence the cost is \(|D|+|I|+|(I\setminus D)\sym T|\le 2|I|+|T|\le3q+d\), since \(|T\cap D|\le q\). For any linear combination of such weights \(g\),
\[
 S_D[g]=\sum_{s,E\supseteq D}g(s)w_D(s)\,\mathcal J_E(s),
 \qquad\mathcal J_E(s)=\pi(s)w_E(s)-\pi(s^E)w_E(s^E).
\]
For a maximal nonzero flux, pairing the remaining \(D\)-terms with \(g=g_D\) gives
\[
 S_D[g_D]=\frac12\sum_s
 \frac{\mathcal J_D(s)^2}{\sqrt{\pi(s)\pi(s^D)}}>0.
\]
If every admissible character test were zero, their \(g_D\)-weighted linear combination would be zero too. One can therefore test all admissible characters in both signs without knowing the coefficients of \(g_D\). Product-law ratios depend only on \(D\). No sharpness or conditioning estimate is implicit in this extension.
\end{proof}

Uniformity cannot simply be removed from the unweighted tests. Around the cycle in binary order \(0,1,3,2\) give successive forward edges rates \(3,4,1,1\) and their reverse edges \(2,3,2,2\). In numerical state order \(\pi=(4,7,6,10)/27\). The oriented flux on each edge is \(-2/27\). The two alternating singleton tests both vanish by the flux formula since the sums of forward minus reverse rates on their edge pairs are respectively \(1-1=0\) and \(1-1=0\). The cycle affinity is \(-\log2\), so its entropy production is \(2\log2/27\). This example defeats the specified unweighted family, not every two-leg experiment.

\section{Sharpness for all baseline kernels}\label{sec:lower}
Fix \(q\ge2\). Partition \(2q\) coordinates into pairs \((a_\ell,b_\ell)\), and let \(\mathcal T\) contain all transversals choosing one coordinate from each pair. Let \(T=\{a_1,b_1\}\), \(c_D=(-1)^{|\{\ell:b_\ell\in D\}|}\), \(\gamma,\eta>0\), and \(0<|\alpha|<1\). Use singleton flips at constant rate \(\eta\) and the transversal rates
\begin{equation}
 w_D(s)=2^{-q}\gamma[1+\alpha c_D\chi_T(s)],\qquad D\in\mathcal T.
 \label{eq:trade}
\end{equation}
The chain with \(\alpha=0\) is reversible. Since \(\sum c_D=0\), the escape rates do not depend on \(\alpha\). Every transversal reverses \(\chi_T\). The generator perturbation \(A=W_\alpha-W_0\) is consequently skew-symmetric with zero column and row sums. Thus \(u\) is stationary, but detailed balance fails. The independent single flips make both chains irreducible.

Write \(\mathcal H_d\) for the span of Walsh characters of degree exactly \(d\), orthogonal under \(u\). The reversible part \(W_0\) is diagonal on characters because each of its directions has a constant rate. For a set \(U\), the signed shift of its character by the transversals is governed by
\begin{equation}
 \sum_{D\in\mathcal T}c_D(-1)^{|D\cap U|}
 =\prod_{\ell=1}^q
 \left((-1)^{\one_{\{a_\ell\in U\}}}
             -(-1)^{\one_{\{b_\ell\in U\}}}\right).
 \label{eq:tradeid}
\end{equation}
It vanishes unless \(U\) is itself a transversal. In computing \(A^\top\chi_U\), the term for each shifted \(\chi_U(s^D)\) is multiplied by \(\chi_T(s)\). Hence \(A^\top\) either annihilates the character or maps it to a multiple of \(\chi_{U\sym T}\), another transversal. Consequently \(A=P_q A P_q\) and \(A^\top=P_q A^\top P_q\), where \(P_q\) projects onto \(\mathcal H_q\). In particular, an intervening unperturbed interval changes no degrees for either chain. A stationary passive word starts and ends at degree zero. Reaching a nontrivial action of \(A\) and returning therefore takes at least \(2q\) bit insertions.

For the analogous statement under control, one must treat escape rates separately. Let \(B_{i_1,\ldots,i_k}(C)\) be the degree-\(k\) field derivative formed from a generator contribution \(C\) via \eqref{eq:tilt}, with its diagonal restored by column sums. For \(k\ge1\), the matrix carrying its off-diagonal entries is
\[
 H=2^{-k}\operatorname{ad}_{M_{s_{i_1}}}\cdots
       \operatorname{ad}_{M_{s_{i_k}}}(C),\qquad
 B_{i_1,\ldots,i_k}(C)=H-M_{H^\top\one},
\]
where \(\operatorname{ad}_M(C)=MC-CM\). This holds for repeated indices as well. Every summand of \(H\) is a constant times \(M_v C M_w\) with at most \(k\) multipliers in \(v,w\) combined. For \(C=W_0,A\), or \(W_\alpha\), degree preservation of \(C\) shows that \(H\) changes degree by at most \(k\). Also \(H^\top\one\) has degree at most \(k\) and so its multiplication operator changes degree by at most \(k\).

For \(C=A\) we have the stronger vanishing
\begin{equation}
 \langle \mathcal H_e,B_{i_1,\ldots,i_k}(A)\mathcal H_d\rangle=0
 \qquad\text{if }d+e+k<2q .
 \label{eq:strong}
\end{equation}
For the off-diagonal calculation both characters, after their respective multipliers, must reach degree \(q\). For the diagonal correction between \(\chi_U,\chi_V\) the matrix element is proportional to
\(\langle\one,H(\chi_U\chi_V)\rangle_u\). The two ends now start at degrees zero and \(|U\sym V|\le d+e\), with the same total of at most \(k\) multipliers available. Both arguments prove \eqref{eq:strong}. At \(k=0\) the same statement holds for \(A\) directly.

For completeness, expand each propagator in its time-ordered series, with readout multipliers fixed between intervals. Differentiate the termwise series in the prescribed field parameters at zero. On a bounded time interval absolute convergence of the finite-matrix series and its finitely many derivatives follows by a scalar exponential majorant for bounded field profiles in a neighborhood of zero. Each matrix factor of field derivative order \(k\) is linear in the base generator, including the compensating diagonal. A differentiated word for \(W_\alpha\) is thus the corresponding word for \(W_0\) plus words containing at least one \(A\)-origin factor. On choosing any such factor, the Walsh degree arriving at it from either end is at most the number of observation and derivative legs on that side. This holds even if other \(A\)-origin factors occur, by the degree-change bound. If the chosen factor has derivative order \(k\), the arriving degrees \(d,e\) therefore satisfy \(d+e+k\le\) the total leg budget. Equation~\eqref{eq:strong} kills that word when the budget is below \(2q\). This applies before integration over time profiles, including kernels at coincident insertions interpreted as pulse derivatives. Interval derivatives, wherever taken, preserve equality.

When \(q=1\), on two bits take \(w_a=1+\alpha ab,\ w_b=1-\alpha ab\). The uniform law is stationary and the chain is irreversible for \(0<|\alpha|<1\). Its degree-zero and one-leg data match those of the unbiased chain: baseline bit means vanish and field derivatives without an observable differentiate a total probability of one. This proves the remaining lower bound. The result is worst-case in \(N\) and is not a necessity statement at every fixed \(N\).

\section{Two finite windows, with or without field derivatives}\label{sec:windows}
There are two ways to remove the contact-time differentiation in the upper bound. Their experimental meanings differ. Put
\[
 H_t(h)=M_{\exp(-h\cdot s/2)}e^{tW^h}M_{\exp(h\cdot s/2)} .
\]
Its generator is \(W-M_{v_h}\), where
\[
 v_h(y)=\sum_{x\ne y} W_{xy}
       (e^{h\cdot(s(x)-s(y))/2}-1).
\]
Indeed the gauge cancels the tilted off-diagonal factors, leaving just the modified escape rate. For a hidden reversible chain the gauged generator, and hence \(H_t(h)\), is self-adjoint after stationary similarity for every real \(h\). Define
\begin{align}
 K_D(t)&=(f_D\odot e^{tW})M_{\chi_D}, &
 U_I(t)&=-p_I\,\partial_I H_t(0),\nonumber\\
 G_D(t)&=\tfrac12\sum_{I\supseteq D}(-1)^{|I|-|D|}
 \{U_I(t),M_{\chi_{I\setminus D}}\}, &
 \{A,B\}&=AB+BA.\label{eq:windows}
\end{align}
The sum is over \(\calA\). Using both orders is important because \(U_I(t)\) need not be diagonal at finite time. Let \(S_D(t)\) be \eqref{eq:SD} with \(K_D(t),G_D(t)\) in place of \(K_D,G_D\). Then
\begin{equation}
 \begin{aligned}
 S_D(t)&=0 &&\text{on every hidden null, for every }t>0,\\
 t^{-2}S_D(t)&\longrightarrow S_D &&\text{on the actual chain as }t\downarrow0.
 \end{aligned}
 \label{eq:finlim}
\end{equation}
For the null statement, the symmetry of \(e^{tW}\) after similarity gives \(K_D(t)^\dagger=p_DK_D(t)\), where the dagger denotes the stationary adjoint. All \(U_I(t)\) and the symmetrized \(G_D(t)\) are self-adjoint. For the limit, \(f_D\) has zero diagonal, so \(K_D(t)=tK_D+O(t^2)\). The mixed derivative of \(v_h(y)\) at zero is \(p_I\chi_I(y)\lambda_I(y)\). Expanding the gauged exponential yields \(U_I(t)=tV_I+O(t^2)\), giving \eqref{eq:finlim}. Each derivative of \(H_t\) applies either to a physical field or to one of its two endpoint multipliers, spending one leg either way. The two-window scalar thus uses no more legs than the contact formula. This supplies a positive finite lag for any particular alternative by continuity. It supplies no model-independent finite cadence or finite-sample estimate of a field derivative.

Alternatively, fix a calibrated amplitude \(r>0\) and, for \(\xi\in\{-1,1\}^I\), set \(h_i=r\xi_i\) on \(I\) and zero elsewhere. Let
\[
 c_I^r(x,y)=\prod_{i\in I}\sech\!\left(r(s_i(x)-s_i(y))/2\right),\qquad
 A_I^r(t)=\frac{-p_I}{(2\sinh r)^{|I|}}
       \sum_\xi\bigg(\prod_{i\in I}\xi_i\bigg)c_I^r\odot H_t(r\xi).
\]
Here \(r\xi\) is extended by zero outside \(I\). The symmetric mask is optional in the algebra and gives bounded individual endpoint factors in the measured score. Each \(A_I^r(t)\) is null-self-adjoint. Its order-zero part cancels by the sign sum. In its first time derivative the off-diagonal part is independent of the signs and cancels as well. In the exit-rate contribution from an actual direction \(E\) the average
\[
 2^{-|I|}\sum_\xi \bigg(\prod_{i\in I}\xi_i\bigg)
          e^{-r\sum_{i\in I\cap E}\xi_i s_i}
 =\one_{\{I\subseteq E\}}(-\sinh r)^{|I|}\chi_I(s)
\]
leaves exactly \(A_I^r(t)=tV_I+O(t^2)\). Replacing \(U_I(t)\) by \(A_I^r(t)\) throughout \eqref{eq:windows} therefore gives another exact hidden zero at all positive lags and the same \emph{rescaled} contact limit. An individual term is an expectation over three snapshots and a field in one window: the \(\chi\)'s and masks use only endpoint labels; the gauge is an endpoint weight. For fixed \(I\supseteq D\) it need only read and control coordinates in \(I\). Each arm starts from the baseline stationary law and applies its assigned field, if any. One combines the resulting means across arms. This finite-field protocol sums responses of all perturbative orders. It cannot strengthen or invalidate the below-\(2q\) indistinguishability result.

\section{The conditioning of the selected contact means}\label{sec:conditioning}
Algebraic completeness alone gives no useful separation at small entropy production. Here is a bound, and an example attaining its exponent, for the specific means \eqref{eq:SD}. Write \(M=|\calD|\) and suppose the declared rates lie in \([r,R]\), \(0<r<R\), with \(\Delta=R-r\). All expectations in this section use the actual uniform stationary law. Let \(K\) bound the number of strict supersets of a direction in \(\calD\), \(Q=\sum_D Q_D\), and \(m=\max_D\pos{S_D}\). In the normalization of Section~\ref{sec:power}, \(Q/R\le\sigma\le Q/r\): each edge contributes \(\tfrac12 j_D^2/\xi\) to the entropy average for some \(\xi\in[r,R]\), by the mean-value theorem for \(\log\). For \(m\le\Delta^2\),
\begin{equation}
 Q\le \tfrac12 M\Delta^2 A_q^2
          (m/\Delta^2)^{1/2^{q-1}},\qquad
 A_1=\sqrt2,\quad A_h=(2+KA_{h-1})^{1/2}.
 \label{eq:conditioning}
\end{equation}
In fact \(j_E\) changes sign under \(E\), so
\[
 |\E_u[w_Dj_E]|=\tfrac12|\E_u[(w_D-w_D^E)j_E]|
 \le \tfrac12\Delta\|j_E\|_2,\qquad w_D^E(s)=w_D(s^E).
\]
Thus \(x_D=\|j_D\|_2/\Delta\le1\) satisfies
\(x_D^2\le2m/\Delta^2+\sum_{E\supsetneq D}x_E\).
A maximal direction gives \(x_D\le A_1(m/\Delta^2)^{1/2}\).
Induction from strict supersets, whose maximal chain lengths are smaller, gives \(x_D\le A_h(m/\Delta^2)^{1/2^h}\) at height \(h\). The constants \(A_h\) are nondecreasing, \(h\le q\), and \(m/\Delta^2\le1\), which proves \eqref{eq:conditioning}. It includes \(m=0\) by the same recursion. If \(\Delta=0\) there is no current.

Fix \(q\ge2,\ 0<\beta<1/2,\ 0<|\ep|\le\beta\). On bits \(a,b,c_2,\ldots,c_q\) use nested directions \(D_h=\{a,c_2,\ldots,c_h\}\), \(E_h=\{b,c_2,\ldots,c_h\}\). Write \(u_1=ab,\ u_h=c_h\) for \(h\ge2\), independent symmetric signs under the uniform law, and put \(z_1=\ep,\ z_{h+1}=-z_h^2/\beta\). Give \(D_h,E_h\) the respective rates
\[
 1+(z_hu_h+\beta u_{h+1}),\quad
 1-(z_hu_h+\beta u_{h+1}) \quad (h<q),
 \qquad 1\pm z_qu_q\quad(h=q).
\]
Add each missing singleton \(c_h\) at unit rate. The rates are in \([1-2\beta,1+2\beta]\). The two currents at level \(h\) are \(\pm 2z_hu_h\) and cancel pointwise, so the uniform law is stationary. For \(D_h\) (respectively \(E_h\)), every strict superset in the declared family lies farther up the same branch. Orthogonality in \eqref{eq:triangle} gives
\(S_{D_h}=S_{E_h}=2z_h^2+2\beta z_{h+1}=0\) for \(h<q\). The two maximal tests equal \(2z_q^2\); each added constant-rate singleton has zero mean since all \(j_E\) average to zero. Therefore
\[
 m=2\beta^2(\ep/\beta)^{2^q},\qquad Q=4\sum_h z_h^2\sim4\ep^2.
\]
No larger exponent than \(1/2^{q-1}\) in \eqref{eq:conditioning} works at fixed \(q,\beta\) on these positive chains. Repeated squaring in polynomial error bounds is classical \cite[Example 1]{kollar}. Its role here is to compare particular response means of legitimate uniformly stationary chains. The example does not say that every response of order \(2q\), or even every passive experiment, shares their poor conditioning.

\section{A fixed-lag, two-snapshot test}\label{sec:power}
Take \(q=2\) in the construction of Section~\ref{sec:conditioning}, retaining the unit-rate flip of \(c\). Put \(\beta=1/4,\ |\ep|\le1/8,\ x=-\ep^2/\beta\) and call the three bits \(a,b,c\). The only jump directions and rates are
\begin{equation}
\begin{array}{c|ccccc}
D&a&b&ac&bc&c\\\hline
w_D&1+\ep ab+\beta c&1-\ep ab-\beta c&1+xc&1-xc&1 .
\end{array}
\label{eq:model}
\end{equation}
Here \(ac\) in a direction means a joint flip of \(a,c\). In a formula for a function it means their product. All five rates lie in \([5/8,11/8]\), their sum is 5 and the stationary law is uniform. The model at \(\ep=0\) is reversible, though its single-flip rates still depend on \(c\). The nonzero contact means \(S_{ac},S_{bc}\) equal \(2\ep^4/\beta^2\).

For positive rates define the baseline entropy production by
\[
 \sigma=\frac12\sum_D \E_u
 \left[(w_D(s)-w_D(s^D))\log\frac{w_D(s)}{w_D(s^D)}\right].
\]
Terms for absent directions are omitted. Averaging first over the independent signs \(ab,c\) gives
\begin{align}
 \sigma={}&\ep\log\frac{1+\beta+\ep}{1+\beta-\ep}
       +\ep\log\frac{1-\beta+\ep}{1-\beta-\ep}
       +2x\log\frac{1+x}{1-x},\nonumber\\
 c_\sigma\ep^2\le{}&\sigma\le C_\sigma\ep^2,\qquad
 c_\sigma=\frac{64}{15},\qquad
 C_\sigma=\frac{160}{99}+\frac{96}{35}+\frac{256}{255}<5.363 .
 \label{eq:sigma}
\end{align}
For the inequalities use \(2v\le\log((1+v)/(1-v))\le 2v/(1-v^2)\) on \(0\le v<1\), applying it at \(|\ep|/(1\pm\beta)\) and \(|x|\). The last term contributes at most \(4x^2/(1-x^2)\le(256/255)\ep^2\) since \(|x|\le1/16\). The lower bound including that term gives the stronger inequality
\begin{equation}
 \sigma\ge 4\ep^2/(1-\beta^2)+4\ep^4/\beta^2 .
 \label{eq:sigplus}
\end{equation}

Define a bounded passive observation on a stationary trial by
\[
 Z_t=\tfrac12[b(t)a(0)-a(t)b(0)]\in\{-1,0,1\},\qquad
 \mu_t(\ep)=\E_\ep Z_t.
\]
Both coordinates are read at each endpoint. Four raw readings produce the difference of two \emph{two}-leg moments. Reversal of the endpoints in any stationary reversible hidden chain shows that \(\E Z_t=0\), whether or not the labels themselves are Markov.

\begin{theorem}[A declared cadence]\label{th:pass}
On \eqref{eq:model}, for every \(0<t\le1/20\) and \(0<|\ep|\le1/8\),
\[
 \operatorname{sign}\mu_t=\operatorname{sign}\ep,\qquad
 t|\ep|\le|\mu_t|\le3t|\ep|,\qquad
 \operatorname{Var}(Z_t)=(1-e^{-8t})/2-\mu_t^2.
\]
At \(t=1/20\), let \(0<\alpha,\gamma<1\) and \(\alpha+\gamma<1\). Reject equilibrium when the mean of \(n\) independent stationary trials satisfies
\[
 |\overline Z_t|>\sqrt{2\log(2/\alpha)/n}.
\]
The size is at most \(\alpha\) against the entire hidden null. The miss probability is at most \(\gamma\) on \eqref{eq:model} whenever \(\sigma\ge\sigma_0>0\) and
\begin{equation}
 n\ge\frac{8C_\sigma\max\{\log(2/\alpha),\log(1/\gamma)\}}
                 {t^2\sigma_0}.
 \label{eq:nup}
\end{equation}
\end{theorem}
\begin{proof}
Under the backward generator \(L=W^\top\), the column of functions \(\phi=(a,b,ac,bc)^\top\) satisfies \(L\phi=R\phi\), where
\[
 R(\ep)=
 \begin{pmatrix}
 -4 &-2\ep&-2(\beta+x)&0\\
 2\ep&-4&0&2(\beta+x)\\
 -2(\beta-x)&0&-6&-2\ep\\
 0&2(\beta-x)&2\ep&-6
 \end{pmatrix}.
\]
For example, only \(a\) and \(ac\) jumps change \(a\), giving \(La=-2a(w_a+w_{ac})\). The other rows follow by summing the directions that change the corresponding monomial. Orthogonality of \(\phi\) under \(u\) gives \(\mu_t=\ell(e^{tR})\), \(\ell(B)=(B_{21}-B_{12})/2\). Also \(\ell(R)=2\ep\).
Let \(H=\diag(1,-1,1,-1)\). Since \(R(-\ep)=HR(\ep)H\), \(\ell(R^n)\) is odd in \(\ep\). In maximum row-sum norm \(\|R(\pm\ep)\|_\infty\le7\) and \(\|R(\ep)-R(-\ep)\|_\infty=4|\ep|\). The telescoping difference of the \(n\)th powers is bounded by \(4|\ep|n7^{n-1}\). Applying \(\ell\) to half this difference and summing over \(n\ge2\) yields
\[
 |\mu_t-2\ep t|\le2|\ep|t(e^{7t}-1).
\]
Since \(e^{7/20}<3/2\), this gives both magnitude bounds and the sign. The product \(ab\) changes sign under four directions with total rate 4, hence \(L(ab)=-8ab\). Using \(Z_t^2=(1-a(t)b(t)a(0)b(0))/2\) proves the variance identity.

Hoeffding's inequality for variables in \([-1,1]\) gives the asserted size. The alternative margin is at least \(t\sqrt{\sigma_0/C_\sigma}\). Under \eqref{eq:nup} the threshold is at most half that margin. Missing therefore requires a one-sided deviation of at least half the margin whose probability is at most \(\exp[-nt^2\sigma_0/(8C_\sigma)]\le\gamma\).
\end{proof}
For example, \(\alpha=.05,\ \gamma=.1,\ \sigma_0=.01\) give \(6{,}330{,}637\) trials from the sufficient bound. Even here the exponent is more informative than the conservative prefactor. All time and rate units in the example are fixed as \(\ep\to0\). Figure~\ref{fig:cadence} compares the two means on this same family.
\begin{figure}[!htb]
\centering
\includegraphics[width=.93\linewidth]{figures/contact_and_cadence.pdf}
\caption{\textbf{Weak driving on one three-bit family.} On \eqref{eq:model} with \(\beta=1/4\), positive \(\ep\) ranges from \(1/1024\) to \(1/8\). Left: the curve is \(m=2\ep^4/\beta^2\); circles evaluate the signed tests on all eight states. Right: the curve uses \(e^{R/20}\); circles use the full transition kernel. Both axes are logarithmic, with separate vertical scales. The weak-drive orders \(\sigma^2\) and \(\sqrt{\sigma}\) describe means, not sample counts.}
\label{fig:cadence}
\end{figure}

\FloatBarrier
\section{Information in the whole experiment}\label{sec:info}
We now compare \eqref{eq:model} with its own equilibrium member. A lower bound for this one comparison applies to any test valid against the larger equilibrium null. Throughout this section the size and miss-probability limits satisfy \(0<\alpha,\gamma<1\) and \(\alpha+\gamma<1\). Write \(k_{\alpha,\gamma}=\kl(1-\gamma\Vert\alpha)>0\), with
\[
 \kl(p\Vert z)=p\log(p/z)+(1-p)\log[(1-p)/(1-z)].
\]
Data processing to the binary decision gives \(\KL(P_\ep\Vert P_0)\ge k_{\alpha,\gamma}\) for any test with size at most \(\alpha\) and power at least \(1-\gamma\). Monotonicity of binary relative entropy for \(p>z\) gives the stated bound from the actual size and power.

\begin{theorem}[Exposure with complete information]\label{th:full}
Suppose all three coordinates are observed continuously, with predictable fields on all three coordinates satisfying \(|h_i|\le A\), using \eqref{eq:tilt}. The design can use independent randomization, stop adaptively and use independent uniform preparations at no charge, without observations of the preparation dynamics. If total running time has a hard cap \(T\), any test of size at most \(\alpha\) and power at least \(1-\gamma\) against the member \(\ep\ne0\) of \eqref{eq:model} requires
\[
 T\ge 2e^{-2A} k_{\alpha,\gamma}/\sigma.
\]
\end{theorem}
\begin{proof}
Condition on the protocol seed, or include it with its common law. On a realized path the same predictable policy function is evaluated under both models. The product of jump density ratios, including the exponential of minus the integrated escape-rate difference, is their likelihood ratio. Uniform preparations have likelihood ratio one. Taking the logarithm and expectation, compensating each jump by its alternative predictable intensity, gives
\begin{align*}
 \KL(P_\ep\Vert P_0)&=\E_\ep\int\sum_D e^{\theta_D}
 [w_D^\ep\log(w_D^\ep/w_D^0)-w_D^\ep+w_D^0]\,dt ,\\
 \theta_D&=h\cdot(s^D-s)/2 .
\end{align*}
The common bounded stopping rule restricts the integral to the observed intervals, and conditioning and the chain rule allow intervening common resets. Equivalently one can apply the formula successively to stopped blocks and truncate before taking bounded-exposure limits. All active reference rates are positive and intensities are uniformly bounded. Since \(\theta_D\le2A\) and \(v\log(v/w)-v+w\le(v-w)^2/w\), the integrand is at most \(e^{2A}d_\ep\), where pointwise
\[
 d_\ep=\sum_D\frac{(w_D^\ep-w_D^0)^2}{w_D^0}
       =\frac{2\ep^2}{1-\beta^2}+\frac{2\ep^4}{\beta^2}\le\sigma/2
\]
by \eqref{eq:sigplus}. Apply the binary decision lower bound.
\end{proof}

Repeating the passive experiment of Theorem~\ref{th:pass} requires exposure \(nt\), so the inverse-\(\sigma\) exponent is matched on this family, with fixed error probabilities, field bound and free preparation. Charging for equilibration, increasing the field bound with \(1/|\ep|\), or changing what is learned during a reset would give a different comparison.

\begin{theorem}[An invisible sign]\label{th:sign}
Instead observe continuously only \(a\), or only the pair \((a,c)\), and act only on the observed coordinates. A policy may depend predictably on the entire observed history, past blocks and independent randomness. Suppose every block starts freshly from \(u\), lasts at most \(T_0\), and fields have \(|h_i|\le A\), with \(A,T_0\) fixed independently of \(\ep\). For \(m=1,2\) respectively set
\[
 C_m=\frac{4096}{9}\exp\!\left(\frac{1373}{144} e^{mA}T_0\right).
\]
With a maximum of \(n\) blocks, any test with the preceding size and power has
\begin{equation}
 n\ge \frac{k_{\alpha,\gamma}}{C_m\ep^4}
   \ge \frac{c_\sigma^2 k_{\alpha,\gamma}}{C_m\sigma^2}.
 \label{eq:nlow}
\end{equation}
\end{theorem}
\begin{proof}
Flipping \(b\) maps \eqref{eq:model} at \(\ep\) to the same model at \(-\ep\). It preserves \(u\), the observation record and every allowed field evaluated on that record. This applies also to the observed jump times and to stopping rules. Thus for each specified policy the complete observed law of a block satisfies \(Q_\ep=Q_{-\ep}\). Evenness alone is not a rate of information loss. We bound the distance to the reference law.

Include the experimenter's independent random seeds in the transcript from the outset. Fix their values, the preceding observations and the resulting policy for one block. Under this conditioning, use the full-state reference path law \(P_0\) for a new uniform start, and write \(J\) for its number of jumps before the block ends. Since all rates are quadratic in \(\ep\), the full likelihood extends pathwise to an entire function of \(z\):
\[
 L_z=\exp\!\left[-\int(zb_1+z^2b_2)\,dt\right]
       \prod_{j=1}^J(1+z d_j+z^2e_j).
\]
The coefficients in this display are evaluated along the one fixed realization with the same history-dependent fields. From \eqref{eq:model}, \(|d_j|\le 1/(1-\beta)=4/3,\ |e_j|\le1/\beta=4\). The absolute coefficients of the escape-rate perturbation before integration obey \(|b_1|\le 2e^{mA}\) and \(|b_2|\le 8e^{mA}\). Indeed two directions have linear and two have quadratic differences, and each tilt multiplier is at most \(e^{mA}\). The reference total rate is at most \(5e^{mA}\), so \(J\) is stochastically dominated by a Poisson variable of mean \(5e^{mA}T_0\), also under bounded predictable feedback, by thinning a constant-rate clock.

On the circle \(|z|=\rho=1/4\),
\[
 |L_z|\le M=\exp(e^{mA}T_0)(19/12)^J .
\]
The power-series coefficients are bounded by \(M\rho^{-k}\). Averaging \(L_\ep,L_{-\ep}\) discards all odd terms and \(L_0=1\). Thus for \(|\ep|\le\rho/2\),
\[
 \left|\frac{L_\ep+L_{-\ep}}2-1\right|
 \le M\frac{\ep^2/\rho^2}{1-\ep^2/\rho^2}
 \le \frac43 M\ep^2/\rho^2 .
\]
Squaring and averaging under \(P_0\) bounds the chi-squared divergence of the symmetric full-path mixture from \(P_0\). The Poisson exponential moment contributes the factor
\(\exp[5e^{mA}T_0((19/12)^2-1)]\). Together with the squared leading exponential in \(M\), this yields \(C_m\ep^4\). The observed pushforward of the mixture is exactly \(Q_\ep\). Conditional expectation of its density contracts chi-squared divergence, and relative entropy is bounded by chi-squared divergence. Therefore \(\KL(Q_\ep\Vert Q_0)\le C_m\ep^4\) uniformly over all admissible one-block policies.

For the same fixed history under either hypothesis the policy is the same function, and the independent reset again has law \(u\). Thus the one-block bound holds for the two conditional observation laws at each history, even when the distribution of that history differs between hypotheses. The KL chain rule bounds the complete \(n\)-block divergence by \(nC_m\ep^4\), including protocols that stop early by padding with empty blocks. Applying binary data processing and \eqref{eq:sigma} proves \eqref{eq:nlow}.
\end{proof}

This is a block lower bound for the entire observed law, not a lower bound just for a selected moment. Extra snapshots within a fixed block cannot circumvent it. Its coefficient deteriorates exponentially with \(T_0\), and the argument does not split an uninterrupted, increasingly long experiment into independently prepared blocks. The result also requires the control policy itself to respect the symmetry. Controlling \(b\) while omitting it from the readout need not do so.

\section{A bounded one-bit score and its limits}
The lower bound on the sign-invariant observation is not exact invisibility. In a weak-drive neighborhood of \eqref{eq:model}, a particular bounded-duration experiment using only \(a\) achieves the block exponent in \eqref{eq:nlow}. The experiment uses the same calibrated tilt and fresh stationary preparations. Its coefficient need not be favorable.

Keep \(r>0\) fixed. In the notation of Section~\ref{sec:windows} let \(K(t)=K_{\{a\}}(t)\), \(A(t)=A_{\{a\}}^r(t)\). In four adjacent windows of duration \(\tau\) consider
\[
 \mathcal T(\tau,\ep)=\one^\top[K(\tau)A(\tau)^3+A(\tau)^3K(\tau)]\pi .
\]
Under every hidden null \(K\) at finite time is skew-adjoint and \(A\) self-adjoint, so \(\mathcal T=0\). There is a simple physical score for this expression. Choose equiprobably whether one zero-field window comes first or last, and independently choose three uniform signs \(\xi_j\) for the other windows. In those windows set \(h_a=r\xi_j\). Observe only \(a\) at the five adjoining endpoints. If \(y_j,x_j\) are the values of \(a\) at the start and end of window \(j\), with \(j=0\) denoting the zero-field window, set
\[
 Y=\frac{2\xi_1\xi_2\xi_3}{\sinh^3 r}\,
       \frac{1-x_0y_0}{2}\,y_0
       \prod_{j=1}^3\frac{\exp[-r\xi_j(x_j-y_j)/2]}
                            {\cosh[r(x_j-y_j)/2]} .
\]
Summing the weighted arm probabilities in chronological order produces exactly \(\E Y=\mathcal T\). Each tilted factor has magnitude at most \(e^r/\cosh r\), so \(|Y|\le B_r=2[e^r/(\sinh r\cosh r)]^3\).

To read the leading term put \(\lambda=w_a+w_{ac}=2+\ep ab+(\beta+x)c\). The two factors at first order in time are \(K=F_{\{a\}}M_a\) and \(V=M_{a\lambda}\). For the coefficient of \(\tau^4\), pairing the second product against reversed transitions yields
\[
 \one^\top(KV^3+V^3K)u
 =\E_u[\lambda^3(j_a+j_{ac})]
 =2\E[(2+\ep U+(\beta+x)V_0)^3(\ep U+xV_0)],
\]
where \(U=ab,V_0=c\) are independent uniform signs. For \(v=(\ep,\beta+x),\,z=(\ep,x)\), their second and fourth moments give
\[
 6(4+\|v\|^2)(v\cdot z)-4\sum_{i=1}^2 z_i v_i^3.
\]
Here \(v\cdot z=x^2\) by \(\beta x=-\ep^2\), and \(x(\beta+x)^3=-\beta^2\ep^2+O(\ep^4)\). The coefficient of \(\tau^4\) is therefore \(4\beta^2\ep^2+O(\ep^4)\). To justify a \emph{fixed} weak-drive cadence, note that \(\mathcal T\) is jointly analytic in \((\tau,\ep)\) by its finite matrix definition. All four factors vanish at \(\tau=0\). The \(b\)-sign symmetry in Theorem~\ref{th:sign} makes \(\mathcal T\) even in \(\ep\), and exact null validity gives \(\mathcal T(\tau,0)=0\) for all \(\tau\). Its series thus factors as
\[
 \mathcal T(\tau,\ep)=\tau^4\ep^2 f(\tau,\ep^2),\qquad f(0,0)=4\beta^2 .
\]
There is a fixed sufficiently small \(\tau>0\), with \(4\tau\le T_0\) if \(T_0>0\), and a neighborhood of \(\ep=0\) on which \(f\ge2\beta^2\). Provided \(A\ge r>0\), the score then gives a uniform alternative margin proportional to \(\sigma\) in that neighborhood by \eqref{eq:sigma}. The bounded independent-trial argument of Theorem~\ref{th:pass}, now applied to \(Y/B_r\), gives \(O(\sigma_0^{-2})\) blocks. This does not assert a numerical working \(\tau\) for the quartic, stationary one-bit power without controls, or positivity of this signed statistic on all chains.

The timing of these two designs is shown in Figure~\ref{fig:clock}. For scale, at \(\ep=.1\) and total observation time \(0.32\), one uniform preparation gives the passive \(a,b\) score mean \(0.0178550\) and variance \(0.461029\). For the five-snapshot \(a\)-only score with \(r=1.2,\ \tau=.08\), the respective values are \(4.39174\cdot10^{-7}\) and \(0.0280939\). These are model calculations, not fitted signals. They follow by using \(P^h=e^{\tau W^h}\) in each arm: for endpoint weight \(g_j(x,y)\), the first moment multiplies \(g_j\odot P^h\) in time order and the second uses \(g_j^2\odot P^h\), including the squared arm coefficient before averaging over signs and orientation. The two designs have different sensors, fields and snapshot counts. The variance-to-squared-mean ratios are about \(1.45\cdot10^3\) and \(1.46\cdot10^{11}\), respectively. These are not confidence bounds; time \(0.32\) is not the cadence promised in Theorem~\ref{th:pass}.

\begin{figure}[htb]
\centering
\includegraphics[width=.96\linewidth]{figures/protocol_clock.pdf}
\caption{\textbf{Equal total time does not mean equal access.} Each row starts with one independent uniform preparation at \(\ep=0.1\). Circles mark snapshots: both \(a,b\) in the passive row, only \(a\) in the driven rows. The latter two rows are alternative arms of one score, not successive blocks. Each ordering has probability one half; the three field signs are independent and uniform, with \(r=1.2\). The right column describes score variability relative to squared signal, not a confidence or information bound. The displayed horizon \(0.32\) is a benchmark, not a common proven cadence.}
\label{fig:clock}
\end{figure}

\paragraph{A different current can defeat the passive sensor.}
Enable all six single and pair directions on three bits. Let \(w_a=1+\ep abc,\ w_b=1-\ep abc\), with every other rate 1 and \(0<|\ep|<1\). The two nonzero currents cancel pointwise, giving uniform stationarity and positive dissipation. The backward generator preserves two orthogonal spaces, as follows from
\[
 \begin{array}{ll}
 La=-6a-2\ep bc, &L(bc)=-8bc+2\ep a,\\
 Lb=-6b+2\ep ac, &L(ac)=-8ac-2\ep b .
 \end{array}
\]
Both cross-correlations of \(a,b\) vanish at every lag. Even when lag rather than choice of sensor is the problem, a finite grid can alias a current. For the rotating two-bit chain at the end of Section~\ref{sec:lower}, \(L\) on \((a,b)\) is a rotation generator of angular frequency \(2|\alpha|\) plus \(-2I\), so the cross asymmetry vanishes, for instance, at \(t=\pi/|\alpha|\). The bound \(t\le1/20\) in Theorem~\ref{th:pass} is proved for the rates \eqref{eq:model}, not by the two-leg order of the observable.

\paragraph{The cost of preparation.}
Starting a reversible generator from a point mass need not give zero cross asymmetry. For instance on \eqref{eq:model} at \(\ep=0\), conditional on \(a,b,c\), the derivative of the mean at \(t=0\) is \((aLb-bLa)/2=2\beta abc\). A stationary-null test is not valid conditional on an arbitrary previous observation. One can replace independent preparation by a priced wait only under additional assumptions. Suppose that every allowed baseline hidden null and alternative satisfies the \emph{known common} bound \(\sup_s\|P_g(s,\cdot)-\pi\|_{\rm TV}\le Ce^{-\lambda g}\). Choose the next protocol using only completed blocks. Wait an uncontrolled time \(g\), ignoring the observations during the wait. Conditional on the record \emph{before} waiting, the new starting law is a mixture of the rows of \(P_g\), so convexity gives the same bound. This assertion does not hold if one conditions on the state revealed at the end of the wait. For a score \(|Y|\le B\) this changes its conditional mean by at most \(2BCe^{-\lambda g}\). If its stationary alternative mean in the appropriate sign is at least \(m_0>0\), choose a wait with \(Ce^{-\lambda g}\le m_0/(8B)\). With \(\eta=Ce^{-\lambda g}\), the corrected null level is \(2B\eta\) and the alternative conditional mean in its specified sign is at least \(m_0-2B\eta\). Their difference is at least \(m_0/2\). For a fixed number of blocks, a threshold halfway across that gap and conditional Hoeffding in both signs give order \(B^2/m_0^2\) blocks for fixed errors. For the \(a,b\) test, \(m_0=t\sqrt{\sigma_0/C_\sigma}\), so total waiting plus observation time is \(O(\sigma_0^{-1}\log(1/\sigma_0))\) as \(\sigma_0\downarrow0\), at fixed mixing constants. The comparison class in Theorem~\ref{th:order} has no such mixing promise. Its preparation time cannot be inferred from the three-bit generator's gap.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}